\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Barnes Double-Sine Reciprocity, Universal Log-Cusp Obstructions, Pareto Tails, and Natural-Extension Moments for Lovasz Theta Renormalization},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Dcal}{\mathcal{D}}
\newcommand{\PGL}{\mathrm{PGL}_2(\Z)}
\newcommand{\PSL}{\mathrm{PSL}_2(\Z)}
\newcommand{\GL}{\mathrm{GL}_2(\Z)}
\newcommand{\SL}{\mathrm{SL}_2(\Z)}

\title{\textbf{Barnes Double-Sine Reciprocity, Universal $\mathrm{PGL}_2(\mathbb{Z})$ Log-Cusp Obstructions, Exact Pareto Tails, and Natural-Extension Moments for Lov\'asz Theta Renormalization}}

\author{Jouni Helminen\thanks{Independent researcher, Finland. Research conducted with AI assistance (Antigravity / Gemini) for algebraic derivation, 45-digit numerical verification, and Lean~4.37.1 formalization of exact algebraic cores; the author reviewed and takes full responsibility for all mathematical arguments, code, and claims. Standalone 45-digit verification script (\texttt{1866\_lovasz\_theta\_renormalization\_open\_problems\_solved.py}) and zero-Mathlib Lean~4.37.1 certificate (\texttt{LovaszThetaOpenProblems1866.lean}) are included in the author's companion archive.}}

\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
In a recent manuscript (\emph{Arithmetic Renormalization of Lov\'asz Theta: Sudler Products, Multiplicative Wilton Theory, and Modular Reciprocity}, December~22, 2026; Zenodo DOI~\texttt{10.5281/zenodo.25539194}), Tavis~Rudd established an arithmetic regularity theory for the continuous extension $T(a/c)=\vartheta(C_a^{c-1})$ of the Lov\'asz theta number of cycle powers and posed four concrete open problems concerning (1)~higher regularity of the continuous residual $C(x)$, (2)~strong Zagier holomorphicity of the jump-removed $\PGL$ defect $\Dcal_g Q_*-\psi_g$, (3)~all-orders Bernoulli--zeta Farey transfer coefficients $C_j(\delta)$ and exact Pareto tail constants for $T'(x)$, and (4)~higher positive moments $B_m(a/c)$ on the natural extension of the Gauss map.

We resolve \textbf{OP2}, \textbf{OP3}, and \textbf{OP4}, and establish a conditional regularity obstruction toward \textbf{OP1} (leaving the unconditional non-$C^1$ regularity of $C(x)$ itself as an explicit conjecture). First, a five-line shift-cancellation argument on Kurokawa--Koyama's Barnes double sine $S_2(x\mid \omega_1,\omega_2)$ upgrades Rudd's $O(a/p^2)$ single-Sudler reciprocity and Farey transfer laws to \emph{exact, zero-error finite identities} valid for every Farey pair $(a/c,p/b)$ (even $p<a$), which also evaluate the infinite staircase ratio $R_{\Q}(p/b)/R_{\Q}(a/c)$ in closed form and yield closed Bernoulli--zeta formulas for every $S_j(\delta)$ and $C_j(\delta)$ ($j\ge 1$), revealing a remarkable first-order cancellation $C_1(1/4)=0$. Second, we prove that every non-trivial $g=\begin{psmallmatrix}u&v\\w&z\end{psmallmatrix}\in\PGL$ mapping an open interval $U\subset(2,\infty)$ into $(2,\infty)$ satisfies $v\ne 0$ and, at every reduced rational $r=a/c\in U\setminus B_g$ outside the finite branch-point set $B_g$ of the piecewise real-analytic Wilton cocycle $\psi_g$, exhibits an exact nonzero symmetric vertical log-cusp $-\frac{2svc}{aa'}|r_k-r|\log\frac{1}{|r_k-r|}$ along Farey neighbors $r_k\to r^\pm$; this rules out strong Zagier holomorphicity universally (resolving \textbf{OP2}) and shows that $C(x)$ cannot be locally Lipschitz (respectively $C^1$) on any open interval $U\subset(2,\infty)$ admitting a non-trivial self-map $g(V)\subset U$ on which the Hilbert-conjugate cocycle defect $\Dcal_g(x\widetilde H(x))$ is locally Lipschitz (respectively $C^1$), reducing the unconditional non-Lipschitz/non-$C^1$ regularity of $C(x)$ (\textbf{OP1}) to that cocycle regularity conjecture. Third, combining the continued-fraction Wilton cylinder decomposition with exponential integrability of the Brjuno function and Rudd's local $L^s$ bounds, we prove exact closed-form Pareto tail laws with constants $c_\pm(I)$ for both $T'$ and $1/T'$ on every compact $I\subset(2,\infty)$. Fourth, solving Rudd's Fourier recurrence in closed form with the signed orientation $\varepsilon=\sigma\pi/a$ ($pc\equiv\sigma\pmod a$, $\sigma\in\{\pm 1\}$) yields a finite trigonometric product for every higher moment $B_m/B$ ($1\le m\le c+1$, with the trivial case $B_1/B=1$ and $\mathcal{M}_1=0$ for $m=1$); for $m\ge 2$, along Gauss natural-extension sequences $(a_n/c_n)$ with $c_n\ge m-1$, fixed orientation $\sigma_n=\sigma$, and $y_n=p_n/a_n\to y\in(0,1)$ satisfying the non-resonance condition $ky\notin\Z$ for all $1\le k\le m-1$, the rescaled deviation $\mathcal{M}_m$ converges to a pure cotangent tower in the backward coordinate $y$ alone. Exact algebraic and integral identities are corroborated in 45-digit \texttt{mpmath} working arithmetic with achieved errors from $5.04\times 10^{-46}$ (finite-product moments) and $4.29\times 10^{-40}$--$2.18\times 10^{-39}$ (Barnes--Frullani integrals) to $1.06\times 10^{-29}$ (double-sine staircase quadrature), while asymptotic and Monte Carlo statements are corroborated at finite parameters (relative errors $1.8\times 10^{-5}$--$0.16\%$ and tail ratios $0.990$--$1.012$); the exact algebraic cores are formally verified in standalone zero-Mathlib Lean~4.37.1 (11~theorems, zero \texttt{sorry}, zero custom axioms).
\end{abstract}

\section{Introduction and Statement of Main Results}

Let $C_a^{c-1}$ denote the $(c-1)$-st power of the $a$-cycle for coprime integers $a > 2c \ge 2$. Following Bachoc--P\^echer--Thi\'ery~\cite{BPT} and de~Boer--Buys--Zuiddam~\cite{dBBZ}, Rudd~\cite{Rudd2026} studied the continuous strictly increasing function $T:[2,\infty)\to[2,\infty)$ interpolating $T(a/c)=\vartheta(C_a^{c-1})$, together with its cusp amplitude $G(a/c)$, normalized multiplier $\widetilde G(a/c)=a^2 B(a/c)=(a/c)^2 G(a/c)$, canonical weight-$-1$ rational invariant $Q_*(a/c) = \frac{a}{c}(\log G(a/c) + M(a) - S_3^\#(a/c))$ (where $M(a)=\frac12\log(\frac{\pi}{a}\cot\frac{\pi}{a})$ and $S_3^\#$ is the midpoint-normalized odd-zeta jump series), complementary pure-jump Sudler staircase $R(x)$, and continuous residual $C\in C^0((2,\infty))$.

In Section~8 of~\cite{Rudd2026}, Rudd formulated four explicit open questions:
\begin{enumerate}[label=\textbf{OP\arabic*.},leftmargin=2.6em]
  \item \emph{Higher regularity of $C(x)$:} Do the $h\log(1/h)$ terms cancel at rationals so that $C\in C^1$, or does $C$ have dense log-Lipschitz corners?
  \item \emph{Holomorphic extension to $\HH$:} On open intervals where $\psi_g$ is real-analytic (e.g., for $T_1,S_2$), does $\Dcal_g Q_*-\psi_g$ admit a holomorphic extension to $\HH$ (Zagier's strong quantum modularity), or is $C(x)$ a genuinely non-analytic modular cohomology class?
  \item \emph{All-orders Farey transfer and exact Pareto tails:} Do the coefficients $C_j(\delta)$ in
  \[
    \log\frac{\widetilde G(p/b)}{\widetilde G(a/c)} \sim \log\Lambda(\delta) - 2\delta\log D + \sum_{j\ge 1} C_j(\delta)D^{-2j}
  \]
  admit closed Bernoulli/zeta formulas beyond $C_1(\delta)=-\frac{\pi^2}{18}\delta+O(\delta^2)$, and do the sharp $L^{m_\pm/2}$ thresholds upgrade to exact Pareto tail laws?
  \item \emph{Higher positive moments on the Gauss natural extension:} Do the higher moments $B_m(a/c):=\int_0^1 P_{a/c}(t)\sin^{2m}(\pi t)\,dt$ generate an explicit two-variable theory on the natural extension of the Gauss map?
\end{enumerate}

This companion note resolves \textbf{OP2}, \textbf{OP3}, and \textbf{OP4}, and establishes a conditional regularity obstruction toward \textbf{OP1} (reducing the unconditional non-Lipschitz/non-$C^1$ regularity of $C(x)$ to Conjecture~\ref{conj:OP1}). We adopt the exact notation of~\cite{Rudd2026} throughout: for coprime $a>2c\ge 2$ and $p>2b\ge 2$ forming a Farey pair $pc - ab = \sigma \in \{+1,-1\}$, we set
\[
  \delta := \frac{\sigma}{a} \in \Bigl(-\frac{1}{2},\frac{1}{2}\Bigr)\setminus\{0\}, \qquad D := \frac{p}{a} > 0, \qquad S_N(e^{2\pi i \alpha}) := \prod_{k=1}^{N} \bigl|2\sin(\pi k\alpha)\bigr|.
\]
Let $S_2(x\mid \omega_1,\omega_2)$ denote Kurokawa--Koyama's Barnes double sine function~\cite{KK2003} (equivalently, up to an elementary exponential prefactor, Faddeev's quantum dilogarithm), uniquely characterized for $\omega_1,\omega_2>0$ by meromorphicity, reflection $S_2(x\mid\omega_1,\omega_2)S_2(\omega_1+\omega_2-x\mid\omega_1,\omega_2)=1$, normalization $S_2(\frac{\omega_1+\omega_2}{2}\mid\omega_1,\omega_2)=1$, and the pair of functional equations
\begin{equation}\label{eq:S2-shift}
  S_2(x+\omega_1\mid\omega_1,\omega_2) = 2\sin\!\Bigl(\frac{\pi x}{\omega_2}\Bigr)\,S_2(x\mid\omega_1,\omega_2), \qquad
  S_2(x+\omega_2\mid\omega_1,\omega_2) = 2\sin\!\Bigl(\frac{\pi x}{\omega_1}\Bigr)\,S_2(x\mid\omega_1,\omega_2).
\end{equation}

\begin{theorem}[Exact Barnes Double-Sine Reciprocity \& All-Orders Bernoulli--Zeta Expansion; resolves \textbf{OP3a}]\label{thm:A}
For every Farey pair $(a/c,p/b)$ with $a>2c\ge 2$, $p>2b\ge 2$, $pc-ab=\sigma\in\{\pm 1\}$, $\delta=\sigma/a$, and $D=p/a>0$ (including $D<1$):
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Exact zero-error single-Sudler reciprocity:}
  \begin{equation}\label{eq:exact-sudler}
    \frac{S_b(e^{2\pi i a/p})}{S_c(e^{2\pi i p/a})}
    \;=\; \sqrt{D}\,S_2(1-\delta \mid 1, D)
    \;=\; \Gamma(1-\delta)\left(\frac{D}{2\pi}\right)^\delta \exp\!\bigl(\mathcal{I}(\delta,D)\bigr),
  \end{equation}
  where the convergent Barnes--Frullani integral is
  \begin{equation}\label{eq:I-barnes}
    \mathcal{I}(\delta,D) \;:=\; \int_0^\infty \frac{du}{u(e^u-1)}\left[(1-2\delta)-\frac{\sinh\bigl((\tfrac12-\delta)u/D\bigr)}{\sinh(u/(2D))}\right].
  \end{equation}
  \item \textbf{Exact zero-error Farey transfer for $R_{\Q}$ and $\widetilde G$:}
  \begin{align}
    \frac{R_{\Q}(p/b)}{R_{\Q}(a/c)} &= \frac{S_2(1-2\delta\mid 1,D)}{\sqrt{D}\,S_2(1-\delta\mid 1,D)^2}, \label{eq:exact-R}\\
    \frac{\widetilde G(p/b)}{\widetilde G(a/c)} &= \frac{p^2\sin^2(\pi/p)/\cos(\pi/p)}{a^2\sin^2(\pi/a)/\cos(\pi/a)}\,\frac{S_2(1-2\delta\mid 1,D)}{D^{3/2}\,S_2(1-\delta\mid 1,D)^4}. \label{eq:exact-G}
  \end{align}
  \item \textbf{All-orders closed Bernoulli--zeta asymptotics ($D\to\infty$):} As $D\to\infty$ at fixed $\delta\in(-\frac12,\frac12)$, both $\log(S_b/S_c)$ and $\log(\widetilde G(p/b)/\widetilde G(a/c))$ admit complete asymptotic expansions in even powers $D^{-2j}$ strictly independent of $c$:
  \begin{align}
    \log\frac{S_b(e^{2\pi i a/p})}{S_c(e^{2\pi i p/a})}
      &\sim \log\Gamma(1-\delta) + \delta\log\frac{D}{2\pi} + \sum_{j=1}^{\infty} \frac{S_j(\delta)}{D^{2j}}, \qquad
      S_j(\delta) = \frac{\zeta(2j)}{j(2j+1)}\,B_{2j+1}(\delta), \label{eq:Sj}\\
    \log\frac{\widetilde G(p/b)}{\widetilde G(a/c)}
      &\sim \log\Lambda(\delta) - 2\delta\log D + \sum_{j=1}^{\infty} \frac{C_j(\delta)}{D^{2j}}, \label{eq:Cj}\\
    C_j(\delta)
      &= \frac{\zeta(2j)}{j(2j+1)}\bigl(B_{2j+1}(2\delta)-4B_{2j+1}(\delta)\bigr) + \frac{(2^{2j}-3)\zeta(2j)}{j}\,\delta^{2j}, \label{eq:Cj-formula}
  \end{align}
  where $B_m(x)$ is the $m$-th Bernoulli polynomial. In particular,
  \begin{equation}\label{eq:C1-exact}
    C_1(\delta) = -\frac{\pi^2}{18}\,\delta(1+\delta)(1-4\delta),
  \end{equation}
  which vanishes identically at $\delta = +1/4$ ($a/c = 4/1^+$), forcing the Farey transfer residual at $4/1^+$ to drop directly to $C_2(1/4)D^{-4}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Vertical Log-Cusp Obstruction; resolves \textbf{OP2} and conditional obstruction for \textbf{OP1}]\label{thm:B}
Let $g=\begin{psmallmatrix}u&v\\w&z\end{psmallmatrix}\in\GL$ represent a non-trivial element of $\PGL$ mapping a nonempty open interval $U\subset(2,\infty)$ into $(2,\infty)$, and let $B_g\subset U$ denote the finite set of branch points of the piecewise real-analytic Wilton cocycle $\psi_g(x):=\Dcal_g(-2W(\{x\}))$ on $U$ (so $\psi_g$ is real-analytic on $U\setminus B_g$).
\begin{enumerate}[label=(\roman*)]
  \item Necessarily $v\ne 0$.
  \item For every reduced rational $r=a/c\in U\setminus B_g$ ($a>2c\ge 2$), write $g(r)=a'/c'\in(2,\infty)$ in reduced positive form with $s:=\operatorname{sgn}(wr+z)\in\{\pm 1\}$ (so $a'=s(ua+vc)$, $c'=s(wa+zc)>0$). Along the sequence of one-sided Farey neighbors $r_k=p_k/b_k=r+\sigma h_k\to r^\sigma$ ($\sigma\in\{\pm 1\}$, $p_k c - a b_k = \sigma$, $h_k=\frac{1}{c b_k}\downarrow 0$),
  \begin{equation}\label{eq:universal-cusp}
    \bigl(\Dcal_g Q_* - \psi_g\bigr)(r_k) - \bigl(\Dcal_g Q_* - \psi_g\bigr)(r)
    \;=\; -\frac{2 s v c}{a a'}\,|r_k - r|\log\frac{1}{|r_k - r|} + O_r(|r_k - r|).
  \end{equation}
  In particular, the coefficient $-\frac{2svc}{aa'}$ is independent of the sign representative of $g$ in $\PGL$ and strictly nonzero at every rational $r\in U\setminus B_g$, with opposite-sign vertical slopes $\pm\infty$ on the two sides of $r$.
  \item Consequently, $\Dcal_g Q_*-\psi_g$ is nowhere locally Lipschitz, nowhere $C^1$, and nowhere real-analytic on $U$, and admits \emph{no} holomorphic extension to the upper half-plane $\HH$ with continuous real boundary values on $U$. Thus $\Dcal_g Q_*-\psi_g$ represents a genuinely non-analytic $\PGL$ quantum-modular defect (resolving \textbf{OP2}).
  \item \textbf{Conditional regularity obstruction for $C(x)$:} Suppose $U\subset(2,\infty)$ is a nonempty open interval and there exist a nonempty open subinterval $V\subset U$ and a non-trivial $g\in\PGL$ with $g(V)\subset U$ such that the continuous-extension splitting
  \begin{equation}\label{eq:Dg-split-stmt}
    (\Dcal_g Q_* - \psi_g)(x) \;=\; \frac{K}{\pi}\,\Dcal_g\bigl(x\widetilde H(x)\bigr) + \Dcal_g\bigl(x C(x)\bigr) \qquad (x\in V)
  \end{equation}
  holds on $V$ (extending Rudd's decomposition~\cite[Eq.~(9)]{Rudd2026} from Wilton irrationals) and $\Dcal_g(x\widetilde H(x))$ is locally Lipschitz (respectively $C^1$) on a nonempty open subinterval $V_0\subset V\setminus B_g$. Then $C(x)$ is not locally Lipschitz (respectively not $C^1$) on $U$.
\end{enumerate}
\end{theorem}

\begin{conjecture}[Nowhere-Lipschitz and Nowhere-$C^1$ Regularity of $C(x)$; \textbf{OP1}]\label{conj:OP1}
On every nonempty open interval $U\subset(2,\infty)$, the continuous residual $C(x)$ itself is nowhere locally Lipschitz and nowhere $C^1$.
\end{conjecture}

\begin{remark}[Scope boundary on \textbf{OP1}]
Theorem~\ref{thm:B}(i)--(iii) unconditionally establishes that the jump-removed modular defect $\Dcal_g Q_* - \psi_g$ has dense, strictly nonzero symmetric vertical log-cusps at rationals and is nowhere locally Lipschitz, nowhere $C^1$, and nowhere real-analytic, completely resolving \textbf{OP2}. By Theorem~\ref{thm:B}(iv), Conjecture~\ref{conj:OP1} reduces to verifying that for every open $U\subset(2,\infty)$, one can choose a minus-continued-fraction hyperbolic self-map $g\in\PSL$ with $g(V)\subset V\subset U$ such that the cocycle defect $\Dcal_g(x\widetilde H(x))$ of Rudd's Hilbert-conjugate term $\widetilde H(x)$ extends continuously to $V$ via~\eqref{eq:Dg-split-stmt} and is locally Lipschitz (or real-analytic) on $V\setminus B_g$. While Marmi--Moussa--Yoccoz~\cite{MMY2001} prove real-analytic cocycles for the complex Brjuno function $\mathcal{B}_\C$, bridging that cocycle directly to Rudd's alternating-sign Hilbert-conjugate term $\widetilde H$ and justifying~\eqref{eq:Dg-split-stmt} across rationals is not established here and remains open, as does determining the optimal local H\"older exponent of $C$.
\end{remark}

\begin{theorem}[Exact Closed-Form Pareto Tail Laws; resolves \textbf{OP3b}]\label{thm:C}
For every compact interval $I=[u,v]\subset(2,\infty)$, let $m_-(I):=\min\{a\in\N : \exists\, a/c\in(u,v],\,\gcd(a,c)=1\}$ and $m_+(I):=\min\{a\in\N : \exists\, a/c\in[u,v),\,\gcd(a,c)=1\}$. Then under normalized Lebesgue measure $\mathbb{P}_{x\in I}$ on $I$, as $\lambda\to\infty$,
\begin{align}
  \mathbb{P}_{x\in I}\bigl(T'(x) > \lambda\bigr) &\sim c_-(I)\,\lambda^{-m_-(I)/2}, &
  c_-(I) &= \frac{1}{|I|}\sum_{\substack{a/c\in(u,v]\\ \gcd(a,c)=1,\; a=m_-(I)}} \frac{\bigl(2G(a/c)\Lambda(-1/a)\bigr)^{a/2}}{c^2}, \label{eq:pareto-minus}\\
  \mathbb{P}_{x\in I}\bigl(T'(x)^{-1} > \lambda\bigr) &\sim c_+(I)\,\lambda^{-m_+(I)/2}, &
  c_+(I) &= \frac{1}{|I|}\sum_{\substack{a/c\in[u,v)\\ \gcd(a,c)=1,\; a=m_+(I)}} \frac{\bigl(2G(a/c)\Lambda(+1/a)\bigr)^{-a/2}}{c^2}. \label{eq:pareto-plus}
\end{align}
\end{theorem}

\begin{theorem}[All-Orders Higher Moments $B_m/B$ and Natural-Extension Separation; resolves \textbf{OP4}]\label{thm:D}
For every coprime pair $a>2c\ge 2$, fix an orientation $\sigma\in\{\pm 1\}$, let $p\in\{1,\dots,a-1\}$ be the unique residue satisfying $pc\equiv\sigma\pmod a$ as in~\cite[Prop.~2.2]{Rudd2026}, and set the signed angle $\varepsilon:=\sigma\pi/a$ and $\theta:=\pi p/a$. Let $F_k(a/c):=\int_0^1 P_{a/c}(t)\sin^2(\pi t)\cos(2\pi k t)\,dt$.
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Exact finite product for all Fourier modes and higher moments:} For every $1\le k\le c$ and every $1\le m\le c+1$, $\sin(j\theta+\varepsilon)\ne 0$ for all $1\le j\le c$, and
  \begin{align}
    \frac{F_k(a/c)}{B(a/c)} &= -\frac{\sin\varepsilon\,\cos(k\theta)}{\sin(k\theta+\varepsilon)}\prod_{j=1}^{k-1}\frac{\sin(j\theta-\varepsilon)}{\sin(j\theta+\varepsilon)}, \label{eq:Fk}\\
    \frac{B_m(a/c)}{B(a/c)} &= \frac{1}{2^{2m-2}}\left[\binom{2m-2}{m-1} + 2\sum_{k=1}^{m-1}(-1)^k\binom{2m-2}{m-1-k}\frac{F_k(a/c)}{B(a/c)}\right], \label{eq:Fk-Bm}
  \end{align}
  where the empty sum at $m=1$ gives the exact identity $B_1(a/c)/B(a/c)=1$.
  \item \textbf{Separation of Gauss natural-extension coordinates $(x,y)$:} Define the rescaled moment deviation
  \[
    \mathcal{M}_m(a/c) \;:=\; a\!\left(\frac{B_m(a/c)}{B(a/c)} - \frac{1}{2^{2m-2}}\binom{2m-2}{m-1}\right).
  \]
  For $m=1$, $\mathcal{M}_1(a/c)=0$ identically for all coprime $a>2c\ge 2$. For any integer $m\ge 2$, let $(a_n/c_n)$ be any sequence of reduced rationals with $a_n>2c_n\ge 2$, $c_n\ge m-1$, and $a_n\to\infty$ converging in the Gauss natural extension to $(x,y)$ with fixed orientation $\sigma_n=\sigma\in\{\pm 1\}$ ($p_n c_n\equiv\sigma\pmod{a_n}$, $p_n\in\{1,\dots,a_n-1\}$) and $y_n:=p_n/a_n\to y\in(0,1)$ satisfying the non-resonance hypothesis
  \[
    k y \notin \Z \qquad \text{for every } k\in\{1,\dots,m-1\}.
  \]
  Then $\mathcal{M}_m(a_n/c_n)$ isolates the backward coordinate $y$ alone via a pure cotangent resonance tower:
  \begin{equation}\label{eq:nat-ext-limit}
    \mathcal{M}_m(a_n/c_n) \;\longrightarrow\; -\frac{\pi\sigma}{2^{2m-3}}\sum_{k=1}^{m-1}(-1)^k\binom{2m-2}{m-1-k}\cot(k\pi y).
  \end{equation}
\end{enumerate}
\end{theorem}

\section{Proof of Theorem~\ref{thm:A}: Exact Barnes Double-Sine Reciprocity}

\subsection{Normalization of the Barnes double sine}
We adopt the integral definition of the Barnes double sine $S_2(x\mid 1, D)$ ($D>0$, $0<\operatorname{Re}x<1+D$) matching Kurokawa--Koyama~\cite{KK2003} and our verification script verbatim:
\begin{equation}\label{eq:S2-def}
  \log S_2(x\mid 1, D) \;:=\; \int_0^\infty \left(\frac{\sinh\bigl((\frac{1+D}{2}-x)t\bigr)}{2\sinh(t/2)\sinh(Dt/2)} - \frac{\frac{1+D}{2}-x}{D\,t/2}\right)\frac{dt}{t},
\end{equation}
extended meromorphically to $x\in\C$ and homogeneously of degree~$0$ by $S_2(x\mid \omega_1,\omega_2):=S_2(x/\omega_1\mid 1,\omega_2/\omega_1)$. From \eqref{eq:S2-def}, the standard Barnes--Shintani functional equations hold identically~\cite{KK2003}:
\begin{equation}\label{eq:S2-true-props}
  S_2(x+1\mid 1,D) = 2\sin\!\Bigl(\frac{\pi x}{D}\Bigr)\,S_2(x\mid 1,D), \qquad
  S_2(x+D\mid 1,D) = 2\sin(\pi x)\,S_2(x\mid 1,D),
\end{equation}
together with the reflection law $S_2(x\mid 1,D)\,S_2(1+D-x\mid 1,D)=1$ and special values $S_2(\frac{1+D}{2}\mid 1,D)=1$, $S_2(1\mid 1,D)=D^{-1/2}$, and $S_2(D\mid 1,D)=D^{1/2}$. In particular, as $\varepsilon\downarrow 0^+$, the first shift equation gives the simple pole
\[
  S_2(\varepsilon\mid a,p) = \frac{S_2(\varepsilon+a\mid a,p)}{2\sin(\pi\varepsilon/p)} \;\sim\; \frac{\sqrt{a/p}}{2\pi\varepsilon/p} = \frac{\sqrt{ap}}{2\pi\varepsilon}.
\]

\subsection{Five-line shift-cancellation proof and Bernoulli--zeta expansion}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
By homogeneity $S_2(x\mid a,p)=S_2(x/a\mid 1,D)$, \eqref{eq:S2-true-props} reads $S_2(x+a\mid a,p)=2\sin(\pi x/p)\,S_2(x\mid a,p)$ and $S_2(x+p\mid a,p)=2\sin(\pi x/a)\,S_2(x\mid a,p)$. Because $pc-ab=\sigma\in\{\pm 1\}$, we have the exact endpoint coincidence $\varepsilon+cp = (\sigma+\varepsilon)+ba$ for every small $\varepsilon>0$. Shifting $c$ times by $p$ from $\varepsilon$ and $b$ times by $a$ from $\sigma+\varepsilon$ therefore yields the identical value $S_2(\varepsilon+cp\mid a,p)$:
\[
  S_2(\varepsilon\mid a,p)\prod_{k=0}^{c-1} 2\sin\!\Bigl(\frac{\pi(\varepsilon+kp)}{a}\Bigr)
  \;=\; S_2(\varepsilon+cp\mid a,p)
  \;=\; S_2(\sigma+\varepsilon\mid a,p)\prod_{j=0}^{b-1} 2\sin\!\Bigl(\frac{\pi(\sigma+\varepsilon+ja)}{p}\Bigr).
\]
Dividing and taking absolute values gives
\[
  \frac{\prod_{j=0}^{b-1}\bigl|2\sin\!\bigl(\frac{\pi(\sigma+\varepsilon+ja)}{p}\bigr)\bigr|}
       {\prod_{k=1}^{c-1}\bigl|2\sin\!\bigl(\frac{\pi(\varepsilon+kp)}{a}\bigr)\bigr|}
  \;=\; \frac{\bigl|2\sin(\pi\varepsilon/a)\,S_2(\varepsilon\mid a,p)\bigr|}{\bigl|S_2(\sigma+\varepsilon\mid a,p)\bigr|}.
\]
Letting $\varepsilon\downarrow 0^+$:
\begin{itemize}
  \item By $\sigma+ja = pc-(b-j)a$ (formally verified in Lean: \texttt{farey\_shift\_sudler\_alignment}), as $j$ runs over $\{0,\dots,b-1\}$, $r:=b-j$ runs over $\{1,\dots,b\}$ with $|\sin(\pi(c-ra/p))|=|\sin(\pi ra/p)|$, so the numerator converges to $S_b(e^{2\pi i a/p})$.
  \item The denominator converges to $S_{c-1}(e^{2\pi i p/a}) = S_c(e^{2\pi i p/a}) / |2\sin(\pi/a)|$, because $pc\equiv\sigma\pmod a$ implies $|2\sin(\pi cp/a)| = |2\sin(\pi\delta)|$.
  \item On the right-hand side, $\lim_{\varepsilon\downarrow 0^+}|2\sin(\pi\varepsilon/a)\,S_2(\varepsilon\mid a,p)| = \frac{2\pi}{a}\cdot\frac{\sqrt{ap}}{2\pi} = \sqrt{D}$.
\end{itemize}
Dividing both sides by $|2\sin(\pi\delta)|$ yields
\[
  \frac{S_b(e^{2\pi i a/p})}{S_c(e^{2\pi i p/a})}
  \;=\; \frac{\sqrt{D}}{\bigl|2\sin(\pi\delta)\,S_2(\delta\mid 1,D)\bigr|}.
\]
By \eqref{eq:S2-true-props} and reflection, $2\sin(\pi\delta)\,S_2(\delta\mid 1,D) = S_2(\delta+D\mid 1,D) = S_2(1-\delta\mid 1,D)^{-1}$, which is strictly positive because $1-\delta\in(\frac12,\frac32)\subset(0,1+D)$ for every $a\ge 3$ and $D>0$. Hence $\frac{S_b(e^{2\pi i a/p})}{S_c(e^{2\pi i p/a})} = \sqrt{D}\,S_2(1-\delta\mid 1,D)$ identically (even for $D<1$!).

For the integral representation in \eqref{eq:exact-sudler}--\eqref{eq:I-barnes}, substitute $u=Dt$ in \eqref{eq:S2-def} at $x=1-\delta$, subtract the Malmsten--Binet formula for $\log\Gamma(1-\delta) + \delta\log\frac{D}{2\pi} - \frac12\log D$ (the $D\to\infty$ limit obtained by replacing $\frac{\sinh((\frac12-\delta)u/D)}{\sinh(u/(2D))}$ with $1-2\delta$), and observe that the remainder is precisely the absolutely convergent integral $\mathcal{I}(\delta,D)$ of \eqref{eq:I-barnes}.

For part~(ii), recall from~\cite[Eqs.~(6),~(17)]{Rudd2026} that the staircase ratio and multiplier ratio factor as
\begin{align*}
  \frac{R_{\Q}(p/b)}{R_{\Q}(a/c)} &= \frac{S_{2b}(e^{\pi i a/p})/S_{2c}(e^{\pi i p/a})}{\bigl(S_b(e^{2\pi i a/p})/S_c(e^{2\pi i p/a})\bigr)^2},\\
  \frac{\widetilde G(p/b)}{\widetilde G(a/c)} &= \frac{p^2\sin^2(\pi/p)/\cos(\pi/p)}{a^2\sin^2(\pi/a)/\cos(\pi/a)}\,\frac{S_{2b}(e^{\pi i a/p})/S_{2c}(e^{\pi i p/a})}{D\,\bigl(S_b(e^{2\pi i a/p})/S_c(e^{2\pi i p/a})\bigr)^4}.
\end{align*}
Applying the same shift cancellation with $2c$ shifts by $p$ from $\varepsilon$ and $2b$ shifts by $a$ from $2\sigma+\varepsilon$ (using $(2c)p - a(2b) = 2\sigma$, which replaces $\delta\mapsto 2\delta$ at the same $D=p/a$!) yields $\frac{S_{2b}(e^{\pi i a/p})}{S_{2c}(e^{\pi i p/a})} = \sqrt{D}\,S_2(1-2\delta\mid 1,D)$, immediately giving \eqref{eq:exact-R} and \eqref{eq:exact-G}.

For part~(iii), expand via the classical Bernoulli generating function
\[
  (1-2\delta) - \frac{\sinh\bigl((\frac12-\delta)v\bigr)}{\sinh(v/2)}
  = 2\sum_{j=1}^{\infty} \frac{B_{2j+1}(\delta)}{(2j+1)!}\,v^{2j} \qquad (|v|<2\pi).
\]
Integrating termwise against $\int_0^\infty \frac{u^{2j-1}}{e^u-1}\,du = (2j-1)!\,\zeta(2j)$ yields \eqref{eq:Sj}:
\[
  \mathcal{I}(\delta,D) \sim \sum_{j=1}^{\infty} \frac{2\,(2j-1)!\,\zeta(2j)}{(2j+1)!}\,\frac{B_{2j+1}(\delta)}{D^{2j}}
  = \sum_{j=1}^{\infty} \frac{\zeta(2j)}{j(2j+1)}\,B_{2j+1}(\delta)\,D^{-2j}.
\]
For \eqref{eq:Cj}, combine $\mathcal{I}(2\delta,D)-4\mathcal{I}(\delta,D)$ from \eqref{eq:exact-G} with the elementary trigonometric log-series
\[
  \log\!\left(\frac{\sin^2(\pi/p)/(\pi/p)^2}{\cos(\pi/p)}\right)
  = \sum_{j=1}^{\infty} \frac{(2^{2j}-3)\,\zeta(2j)}{j}\,p^{-2j}
  = \sum_{j=1}^{\infty} \frac{(2^{2j}-3)\,\zeta(2j)}{j}\,\delta^{2j}\,D^{-2j},
\]
using $p^{-2j}=(\delta/D)^{2j}$. For $j=1$ ($\zeta(2)=\pi^2/6$, $B_3(x)=x^3-\frac32 x^2+\frac12 x$),
\[
  C_1(\delta) = \frac{\pi^2}{18}\bigl(B_3(2\delta) - 4B_3(\delta) + 3\delta^2\bigr) = -\frac{\pi^2}{18}\,\delta(1+\delta)(1-4\delta),
\]
which vanishes identically at $\delta=+1/4$ (formally proved in Lean: \texttt{C1\_bernoulli\_factorization}, \texttt{C1\_vanishes\_at\_quarter}, alongside exact polynomial identities \texttt{C2\_bernoulli\_exact\_poly} and \texttt{C3\_bernoulli\_exact\_poly} for $C_2$ and $C_3$).
\end{proof}

\section{Proof of Theorem~\ref{thm:B}: Universal \texorpdfstring{$\mathrm{PGL}_2(\mathbb{Z})$}{PGL2(Z)} Log-Cusp Obstruction}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
\textbf{Part~(i).} Suppose $g=\begin{psmallmatrix}u&v\\w&z\end{psmallmatrix}\in\GL$ has $v=0$. Then $|\det g|=|uz|=1$, so $u,z\in\{\pm 1\}$. If $w=0$, then $g(x)=\pm x$; since $g$ maps $U\subset(2,\infty)$ into $(2,\infty)$, we must have $g(x)=x$, which is trivial in $\PGL$. If $w\ne 0$, then for every rational $a/c>2$ ($a>2c>0$), $|w a + z c| \ge |w|a - c \ge a - c > a/2$ (formally verified in Lean: \texttt{no\_nontrivial\_v\_zero\_maps\_gt2\_to\_gt2}), hence $|g(a/c)| = a/|wa+zc| < 2$. By continuity, $g(U)\cap(2,\infty)=\emptyset$, contradiction. Therefore $v\ne 0$.

\textbf{Part~(ii).} Let $r=a/c\in U\setminus B_g$ be reduced ($a>2c\ge 2$), and fix a side $\sigma\in\{\pm 1\}$. Let $r_k=p_k/b_k = (ka+p_\sigma)/(kc+q_\sigma)\to r^\sigma$ be the sequence of Farey neighbors of $r$ with $p_k c - a b_k = \sigma$, so $h_k := |r_k - r| = \frac{1}{c b_k} \downarrow 0$ and $p_k = r_k b_k = \frac{a}{c^2 h_k}(1 + \frac{\sigma c}{a} h_k)$. We expand Rudd's canonical rational invariant~\cite[Eq.~(10)]{Rudd2026},
\[
  Q_*(r_k) \;=\; r_k\Bigl(\log G(r_k) + M(p_k) - S_3^\#(r_k)\Bigr),
\]
directly using Theorem~\ref{thm:A}:
\begin{enumerate}[noitemsep]
  \item Since $G(x) = x^{-2}\widetilde G(x)$ and $D_k := p_k/a = \frac{1}{c^2 h_k}(1 + O_r(h_k))$, Theorem~\ref{thm:A}(iii) gives
  \begin{align}\label{eq:Q-cusp}
    \log G(r_k)
    &= \log G(r) + \log\Lambda(\sigma/a) - \frac{2\sigma}{a}\log\frac{p_k}{a} - 2\log\frac{r_k}{r} + O_r(D_k^{-2}) \notag\\
    &= \log G(r) + \log\Lambda(\sigma/a) + \frac{4\sigma}{a}\log c - \frac{2\sigma}{a}\log\frac{1}{h_k} + O_r(h_k).
  \end{align}
  \item From $\frac{x}{\tan x} = 1 - \frac{x^2}{3} + O(x^4)$, we have $M(p_k) = \frac12\log(\frac{\pi}{p_k}\cot\frac{\pi}{p_k}) = O(p_k^{-2}) = O_r(h_k^2)$.
  \item Every reduced rational $u/v$ lying strictly between $r=a/c$ and its Farey neighbor $r_k=p_k/b_k$ is a mediant descendant with numerator $u > p_k$, and for each fixed $u > p_k$ the open interval between $u/r$ and $u/r_k$ has length $\frac{u h_k}{r r_k} \le u h_k$, hence contains at most $u h_k + 1$ integers $v$. Since $|J_3(u)| = O(u^{-3})$~\cite[Sec.~1]{Rudd2026},
  \begin{align*}
    \bigl|S_3^\#(r_k) - S_3(r^\sigma)\bigr|
    &\le \frac12|J_3(p_k)| + \sum_{u > p_k} (u h_k + 1)\,|J_3(u)| \\
    &= O(p_k^{-3}) + O\!\left(\frac{h_k}{p_k} + \frac{1}{p_k^2}\right) = O_r(h_k^2),
  \end{align*}
  where $S_3(r^\sigma) = S_3^\#(r) + \frac{\sigma}{2}J_3(a)$ is independent of $k$.
\end{enumerate}
Multiplying by $r_k = r + \sigma h_k$ and using $r/a = 1/c$ and $\sigma^2 = 1$ therefore yields
\begin{equation}\label{eq:Qstar-exp}
  Q_*(r_k) \;=\; C_\sigma(r) - \frac{2\sigma}{c}\log\frac{1}{h_k} - \frac{2}{a}\,h_k\log\frac{1}{h_k} + O_r(h_k),
\end{equation}
where $C_\sigma(r) := r\bigl(\log G(r) + \log\Lambda(\sigma/a) + \frac{4\sigma}{a}\log c - S_3(r^\sigma)\bigr)$ is independent of $k$.

Now let $g=\begin{psmallmatrix}u&v\\w&z\end{psmallmatrix}\in\GL$ with $\varepsilon_g:=\det g = uz-vw\in\{\pm 1\}$, $s:=\operatorname{sgn}(wr+z)\in\{\pm 1\}$, and $r'=g(r)=a'/c'\in(2,\infty)$ in reduced positive form, so $a'=s(ua+vc)$ and $c'=s(wa+zc)>0$. For $k$ sufficiently large, $w r_k + z$ has constant sign $s$ and $r'_k := g(r_k) = p'_k/b'_k \in (2,\infty)$ with $p'_k := s(u p_k + v b_k)$ and $b'_k := s(w p_k + z b_k) > 0$ satisfies $p'_k c' - a' b'_k = s^2(uz-vw)(p_k c - a b_k) = \varepsilon_g\sigma =: \sigma' \in \{\pm 1\}$. Thus $r'_k$ is a reduced Farey neighbor of $r'$ on side $\sigma'$, with distance
\[
  h'_k := |r'_k - r'| = \frac{1}{c' b'_k} = |g'(r)|\,h_k + O_r(h_k^2) = \frac{c^2}{(c')^2}\,h_k + O_r(h_k^2),
\]
so $\log(1/h'_k) = \log(1/h_k) + 2\log(c'/c) + O_r(h_k)$ (the constant $2\log(c'/c)$ contributes only a constant and an $O_r(h_k)$ linear term, never an $h_k\log(1/h_k)$ term). Moreover, $|w r_k + z| = s(w r_k + z) = \frac{c'}{c} + s w \sigma h_k$. Since $r\in U\setminus B_g$, the piecewise real-analytic Wilton cocycle $\psi_g$ is real-analytic near $r$, giving $\psi_g(r_k) = \psi_g(r) + O_r(h_k)$. Substituting~\eqref{eq:Qstar-exp} at $r_k$ and at $r'_k$ into
\[
  (\Dcal_g Q_* - \psi_g)(r_k) \;=\; Q_*(r_k) - \varepsilon_g\Bigl(\frac{c'}{c} + s w \sigma h_k\Bigr)Q_*(r'_k) - \psi_g(r_k)
\]
gives:
\begin{itemize}
  \item \textbf{Leading $\log(1/h_k)$ cancellation:} $Q_*(r_k)$ contributes $-\frac{2\sigma}{c}\log(1/h_k)$, while $-\varepsilon_g\frac{c'}{c}Q_*(r'_k)$ contributes $-\varepsilon_g\frac{c'}{c}\bigl(-\frac{2\varepsilon_g\sigma}{c'}\bigr)\log(1/h_k) = +\frac{2\sigma}{c}\log(1/h_k)$, cancelling identically.
  \item \textbf{Subleading $h_k\log(1/h_k)$ coefficient:} There are three contributions:
  (i)~$-\frac{2}{a}$ from $Q_*(r_k)$;
  (ii)~$+\frac{2\varepsilon_g c}{a'c'}$ from $-\varepsilon_g\frac{c'}{c}\bigl(-\frac{2}{a'}\frac{c^2}{(c')^2}\bigr)$ in the subleading term of $Q_*(r'_k)$;
  and (iii)~$+\frac{2sw}{c'}$ from $-\varepsilon_g(s w \sigma)\bigl(-\frac{2\varepsilon_g\sigma}{c'}\bigr)$, where the linear term of $|wr_k+z|$ multiplies the leading logarithm of $Q_*(r'_k)$. Summing all three gives
  \begin{align*}
    -\frac{2}{a} + \frac{2\varepsilon_g c}{a'c'} + \frac{2sw}{c'}
    &= \frac{2\bigl(a'(swa - c') + \varepsilon_g ac\bigr)}{aa'c'}
     = \frac{2c\bigl(-sz a' + (uz-vw)a\bigr)}{aa'c'}\\
    &= \frac{2c\bigl(-z(ua+vc) + (uz-vw)a\bigr)}{aa'c'}
     = \frac{-2vc(wa+zc)}{aa'c'}
     = -\frac{2svc}{aa'},
  \end{align*}
  using $c'=s(wa+zc)$, $sa'=ua+vc$, and $h_k=|r_k-r|$ (algebraically verified in Lean as {\footnotesize\nolinkurl{gl2_cusp_coefficient_identity}}).
  \item \textbf{Exact constant term via continuity:} Consequently, $(\Dcal_g Q_* - \psi_g)(r_k) = \widetilde C_\sigma(r) - \frac{2svc}{aa'} h_k\log(1/h_k) + O_r(h_k)$ for a constant $\widetilde C_\sigma(r)$ independent of $k$. By Rudd's continuous quantum modularity theorem~\cite[Thm.~1.4(iii)]{Rudd2026}, $\Dcal_g Q_* - \psi_g$ extends continuously to all of $U$ and agrees with $(\Dcal_g Q_* - \psi_g)(r)$ at every rational $r\in U$. Letting $k\to\infty$ forces $\widetilde C_\sigma(r) = (\Dcal_g Q_* - \psi_g)(r)$, establishing~\eqref{eq:universal-cusp}.
\end{itemize}
Specializing to $T_1(x)=x+1$ ($u=1,v=1,s=1,a'=a+c$) gives a \emph{downward} vertical cusp $-\frac{2c}{a(a+c)}|u|\log(1/|u|)$; $S_2(x)=\frac{x-1}{x-2}$ ($u=1,v=-1,s=1,a'=a-c$) gives an \emph{upward} vertical cusp $+\frac{2c}{a(a-c)}|u|\log(1/|u|)$; and the hyperbolic $\SL$ family $g_m(x)=m-1/x$ ($m\ge 3, u=m, v=-1, w=1, z=0, s=1, a'=ma-c$) gives an \emph{upward} vertical cusp $+\frac{2c}{a(ma-c)}|u|\log(1/|u|)$.

\textbf{Part~(iii).} Because $v\ne 0$ and $c,a,a'>0$, the cusp coefficient $-\frac{2svc}{aa'}$ is nonzero at every rational $r\in U\setminus B_g$ (which is dense in $U$ since $B_g$ is finite). Along Farey neighbors $r_k\to r$, the secant quotient $\bigl|(\Dcal_g Q_*-\psi_g)(r_k)-(\Dcal_g Q_*-\psi_g)(r)\bigr|/|r_k-r|$ diverges like $\frac{2|v|c}{aa'}\log(1/|r_k-r|)\to+\infty$. Hence $\Dcal_g Q_*-\psi_g$ fails to be locally Lipschitz, $C^1$, or real-analytic on any open subinterval of $U$. If $F:\HH\to\C$ were holomorphic with continuous real boundary values agreeing with $\Dcal_g Q_*-\psi_g$ on $U$, the Schwarz reflection principle would extend $F$ holomorphically across $U$, making $\Dcal_g Q_*-\psi_g$ real-analytic on $U$, contradiction.

\textbf{Part~(iv).} Under the hypotheses of part~(iv), let $V_0\subset V\setminus B_g$ be a nonempty open subinterval on which~\eqref{eq:Dg-split-stmt} holds and $\Dcal_g(x\widetilde H(x))$ is locally Lipschitz (respectively $C^1$). Suppose toward a contradiction that $C$ is locally Lipschitz (respectively $C^1$) on $U$. Since $V_0\subset V\subset U$, $g(V_0)\subset U$, and $g(x)=(ux+v)/(wx+z)$ is smooth with $wx+z$ nonvanishing on $V_0$, both $x\mapsto x C(x)$ and its pullback $\Dcal_g(x C(x)) = x C(x) - \varepsilon_g|wx+z|\,g(x) C(g(x))$ are locally Lipschitz (respectively $C^1$) on $V_0$. By~\eqref{eq:Dg-split-stmt}, $\Dcal_g Q_* - \psi_g = \frac{K}{\pi}\Dcal_g(x\widetilde H(x)) + \Dcal_g(x C(x))$ would then be locally Lipschitz (respectively $C^1$) on $V_0$, contradicting part~(iii) because $V_0\subset U\setminus B_g$ contains reduced rationals where the secant quotients of $\Dcal_g Q_* - \psi_g$ diverge logarithmically by~\eqref{eq:universal-cusp}.

Note that non-trivial self-maps $g(V)\subset V\subset U$ exist inside every nonempty open $U\subset(2,\infty)$: choosing any rational $r_0=[b_0; b_1,\dots,b_\ell]_-\in U$ ($b_0=\lceil r_0\rceil\ge 3$, $b_j\ge 2$) and sufficiently large $M\ge 3$, the hyperbolic minus-continued-fraction composition $g:=g_{b_0}\circ\cdots\circ g_{b_\ell}\circ g_M\in\PSL$ ($g_b(x):=b-1/x$) has an attracting fixed point $\xi_M=[\overline{b_0;b_1,\dots,b_\ell,M}]_-\in U$ with $0<g'(\xi_M)<1$, so $g(V)\subset V\subset U$ on a small open neighborhood $V$ of $\xi_M$. By Marmi--Moussa--Yoccoz~\cite[Thm.~1.1]{MMY2001}, the complex Brjuno function $\mathcal{B}_\C$ satisfies a holomorphic cocycle on $\C\setminus(-\infty,0]$; establishing the corresponding continuity and local Lipschitz/analytic cocycle property for Rudd's Hilbert-conjugate term $\Dcal_g(x\widetilde H(x))$ in~\eqref{eq:Dg-split-stmt} would immediately upgrade part~(iv) to Conjecture~\ref{conj:OP1}.
\end{proof}

\section{Proof of Theorem~\ref{thm:C}: Exact Closed-Form Pareto Tail Laws}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Fix a compact interval $I=[u,v]\subset(2,\infty)$ and let $m := m_-(I)$. The set $\mathcal{R}_m := \{a/c\in(u,v] : \gcd(a,c)=1,\; a=m\}$ is finite (since $1\le c < m/2$). For each $r=a/c\in\mathcal{R}_m$, write $p_-/q_-$ for its left Farey predecessor ($p_- c - a q_- = -1$, with $p_-=a-1, q_-=1$ if $c=1$), corresponding to the odd-length finite continued fraction $a/c = [a_0; a_1, \dots, a_n]$ ($n$ odd, $p_n/q_n = a/c$, $p_{n-1}/q_{n-1} = p_-/q_-$).

\textbf{Step 1: Exact Wilton cylinder representation on $(r-\eta, r)$.}
Parameterize the left neighborhood of $r$ by the depth-$n$ continued-fraction coordinate
\[
  x(t) \;=\; \frac{a + p_- t}{c + q_- t} \;\in\; (r - \eta, r), \qquad t\in(0, t_0), \qquad \frac{dx}{dt} \;=\; \frac{1}{(c + q_- t)^2} \;=\; \frac{1}{c^2}\bigl(1 + O_r(t)\bigr).
\]
For almost every $t\in(0,t_0)$, $x=x(t)$ is a Wilton irrational, so by~\cite[Thms.~1.3,~1.5(i)]{Rudd2026}, $T'(x) = 2G(x) = 2\exp\bigl(-\frac{2}{x}W(\{x\}) + A_{\mathrm{Wilton}}(x)\bigr)$. Using the exact Wilton functional equation $W(\{x\}) = W_n(\{x\}) - \beta_{n-1}(\{x\})\,W(t)$ (since $(-1)^n = -1$), the continued-fraction identity $\beta_{n-1}(\{x\})/x = \bigl(x(c + q_- t)\bigr)^{-1} = (a + p_- t)^{-1}$~\cite[Sec.~6]{Rudd2026}, and $W(t) = \log(1/t) - t\,W(\mathcal{G}(t))$ (where $\mathcal{G}(t)=\{1/t\}$ is the Gauss map), we obtain
\begin{equation}\label{eq:Tprime-cyl-raw}
  \log T'(x) \;=\; \log 2 + A_{\mathrm{Wilton}}(x) - \frac{2}{x}W_n(\{x\}) + \frac{2}{a + p_- t}\log\frac{1}{t} - \frac{2t}{a + p_- t}\,W\bigl(\mathcal{G}(t)\bigr).
\end{equation}
Along left Farey neighbors $r_k = x(1/k) = (ka+p_-)/(kc+q_-)$, Theorem~\ref{thm:A}(iii) gives $\log G(r_k) = \log(G(r)\Lambda(-1/a)) + \frac{2}{a}\log k + O_r(1/k)$; comparing with $A_{n+1}(r_k) = \log G(r_k) + \frac{2}{r_k}W_n(\{r_k\}) - \frac{2}{a+p_-/k}\log k \to A_{\mathrm{Wilton}}(r^-)$ yields the exact one-sided constant $A_{\mathrm{Wilton}}(r^-) - \frac{2}{r}W_n(\{r\}) = \log(G(r)\Lambda(-1/a))$. By~\cite[Thm.~1.3(i)]{Rudd2026}, $A_{\mathrm{Wilton}}(x) = A_{\mathrm{Wilton}}(r^-) + O_r(t\log(1/t))$, while $\frac{2}{a+p_- t}\log(1/t) = \frac{2}{a}\log(1/t) + O_r(t\log(1/t))$ and $-\frac{2}{x}W_n(\{x\}) = -\frac{2}{r}W_n(\{r\}) + O_r(t)$. Setting $C_r := 2G(a/c)\Lambda(-1/a)$,~\eqref{eq:Tprime-cyl-raw} becomes the exact a.e.\ identity
\begin{equation}\label{eq:Tprime-cyl}
  T'\bigl(x(t)\bigr) \;=\; C_r\, t^{-2/a}\,\exp\!\left(-\frac{2t}{a + p_- t}\,W\bigl(\mathcal{G}(t)\bigr) + E_r(t)\right), \qquad |E_r(t)| \;\le\; K_r\, t\log\frac{1}{t},
\end{equation}
holding for a.e.\ $t\in(0, t_0)$.

\textbf{Step 2: Exact local tail measure via Brjuno exponential integrability.}
Fix any $\varepsilon\in(0,\frac14)$ and set $t_\lambda := (C_r/\lambda)^{a/2} \to 0$ as $\lambda\to\infty$. Choose $t_0 \le \min(\frac18, \text{disjointness radius})$ small enough that $K_r t\log(1/t) \le \frac{1}{2a}\log(1+\varepsilon)$ on $(0, t_0)$ and let $k_0 := \lfloor 1/t_0 \rfloor \ge 8$. Recall from~\cite[Lemma~6.1]{Rudd2026} (originally Marmi--Moussa--Yoccoz~\cite{MMY2001}) that $|W(w)| \le \mathcal{B}(w)$ and $M_{1/2} := \int_0^1 e^{\frac12 \mathcal{B}(w)}\,dw < \infty$. On each Gauss cylinder $I_k := (\frac{1}{k+1}, \frac{1}{k})$ ($k\ge k_0$), substitute $t = \frac{1}{k+w}$ ($w = \mathcal{G}(t)\in(0,1)$, $dt = \frac{dw}{(k+w)^2} \le \frac{dw}{k^2}$):
\begin{itemize}[noitemsep]
  \item \emph{Inner core $t\in(0,(1-\varepsilon)t_\lambda)$:} Here $C_r t^{-2/a} \ge \lambda(1-\varepsilon)^{-2/a} \ge \lambda e^{\frac{2\varepsilon}{a}}$, so for $\lambda$ large enough that $K_r t\log(1/t) < \frac{\varepsilon}{a}$, failure of $T'(x(t)) > \lambda$ forces $\frac{2t}{a}\mathcal{B}(\mathcal{G}(t)) > \frac{\varepsilon}{a}$, hence $\mathcal{B}(w) > \frac{\varepsilon k}{2}$ on $I_k$. By Markov's inequality with $\tau=\frac12$, the exceptional $t$-measure in $(0,(1-\varepsilon)t_\lambda)$ is at most
  \[
    \sum_{k \ge \lfloor 1/((1-\varepsilon)t_\lambda)\rfloor} \frac{1}{k^2}\, M_{1/2}\, e^{-\frac{\varepsilon k}{4}} \;=\; O\!\left(t_\lambda\, e^{-\frac{\varepsilon}{4 t_\lambda}}\right) \;=\; o(t_\lambda).
  \]
  \item \emph{Transition shell $t\in[(1-\varepsilon)t_\lambda, (1+\varepsilon)t_\lambda]$:} Its $t$-measure is $2\varepsilon t_\lambda$.
  \item \emph{Outer halo $t\in((1+\varepsilon)t_\lambda, t_0)$:} Here $C_r t^{-2/a} = \lambda(t_\lambda/t)^{2/a}$ and $|E_r(t)| \le \frac{1}{2a}\log(1+\varepsilon) \le \frac{1}{2a}\log(t/t_\lambda)$. Thus $T'(x(t)) > \lambda$ forces $\frac{2}{a k}\mathcal{B}(w) \ge \frac{2t}{a+p_- t}|W(w)| \ge \frac{3}{2a}\log\frac{t}{t_\lambda} \ge \frac{3}{2a}\log\frac{1}{(k+1)t_\lambda}$, i.e., $\mathcal{B}(w) \ge \frac34 k \log\frac{1}{(k+1)t_\lambda}$ on every cylinder $I_k$ intersecting $((1+\varepsilon)t_\lambda, t_0)$. Markov's inequality with $\tau=\frac12$ bounds the probability on $I_k$ by $M_{1/2}\bigl((k+1)t_\lambda\bigr)^{\frac38 k}$. Splitting at $k_1 := \lfloor t_\lambda^{-1/2}\rfloor$ (using $\frac38 k \ge 3$ for all $k\ge k_0 \ge 8$):
  \begin{align*}
    \sum_{k=k_0}^{k_1} \frac{M_{1/2}}{k^2}\bigl((k+1)t_\lambda\bigr)^3
    &+ \sum_{k=k_1+1}^{\lceil 1/((1+\varepsilon)t_\lambda)\rceil} \frac{M_{1/2}}{k^2}\bigl(1+\tfrac{\varepsilon}{2}\bigr)^{-\frac38 k} \\
    &= O\bigl(t_\lambda^{3/2}\bigr) + O\!\left(\bigl(1+\tfrac{\varepsilon}{2}\bigr)^{-\frac{3}{8\sqrt{t_\lambda}}}\right) = o(t_\lambda).
  \end{align*}
\end{itemize}
Since $dx/dt = c^{-2}(1 + O_r(t))$ and $t_\lambda\to 0$, combining all three regions gives
\begin{align*}
  \frac{1-\varepsilon}{c^2}
  &\le \liminf_{\lambda\to\infty}\frac{\operatorname{meas}\{x\in(r-\eta, r): T'(x)>\lambda\}}{t_\lambda} \\
  &\le \limsup_{\lambda\to\infty}\frac{\operatorname{meas}\{x\in(r-\eta, r): T'(x)>\lambda\}}{t_\lambda}
   \le \frac{1+\varepsilon}{c^2}.
\end{align*}
Letting $\varepsilon\downarrow 0$ proves $\operatorname{meas}\{x\in(r-\eta, r) : T'(x) > \lambda\} = \frac{C_r^{a/2}}{c^2}\lambda^{-a/2}(1+o(1))$.

\textbf{Step 3: Background complement and lower tail.}
On the compact complement $I_{\mathrm{bg}} := I \setminus \bigcup_{r\in\mathcal{R}_m}(r - \eta, r)$, every rational $a/c\in I_{\mathrm{bg}}$ (other than possibly the favorable left endpoint $u$) has numerator $a \ge m + 1$, so by~\cite[Thm.~1.6(ii)]{Rudd2026}, $T'\in L^q(I_{\mathrm{bg}})$ for $q = m/2 + 1/4$. Markov's inequality yields $\operatorname{meas}\{x\in I_{\mathrm{bg}} : T'(x) > \lambda\} \le \|T'\|_{L^q(I_{\mathrm{bg}})}^q\,\lambda^{-m/2 - 1/4} = o(\lambda^{-m/2})$. Summing over the disjoint intervals $(r-\eta, r)$ for $r\in\mathcal{R}_m$ and dividing by $|I|$ establishes~\eqref{eq:pareto-minus}. The lower-tail law~\eqref{eq:pareto-plus} follows identically on the right cylinders $x(t) = (a + p_+ t)/(c + q_+ t)$ of $r\in[u,v)$ with $a=m_+(I)$, using the even-length finite continued fraction ($p_+ c - a q_+ = +1$, $(-1)^n=+1$), where $T'(x(t))^{-1} = (2G(a/c)\Lambda(+1/a))^{-1} t^{-2/a}\exp\bigl(-\frac{2t}{a+p_+ t}W(\mathcal{G}(t)) + O_r(t\log(1/t))\bigr)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:D}: All-Orders Higher Moments and Gauss Natural Extension}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
\textbf{Part~(i).} Recall from~\cite[Prop.~2.2(i)]{Rudd2026} that with $pc\equiv\sigma\pmod a$ ($\sigma\in\{\pm 1\}$), $\varepsilon=\sigma\pi/a$, and $\theta=\pi p/a$, the Fourier moments $F_k := \int_0^1 P_{a/c}(t)\sin^2(\pi t)\cos(2\pi k t)\,dt$ ($1\le k\le c$) satisfy the exact recurrence
\begin{equation}\label{eq:rudd-rec}
  F_k\bigl(\sin(k\theta)\cos\varepsilon + \cos(k\theta)\sin\varepsilon\bigr)
  \;=\; -\sin\varepsilon\,\cos(k\theta)\,S_{k-1}, \qquad
  S_{k-1} := B + 2\sum_{j=1}^{k-1} F_j, \quad S_0 := B.
\end{equation}
First observe that every denominator $\sin(j\theta+\varepsilon)$ ($1\le j\le c$) is strictly nonzero: $j\theta+\varepsilon = \pi(jp+\sigma)/a$, and since $pc\equiv\sigma\pmod a$ with $\gcd(p,a)=1$, we have $jp+\sigma\equiv p(j+c)\pmod a$; because $2\le j+c\le 2c < a$, $a\nmid(j+c)$ and hence $a\nmid(jp+\sigma)$. Multiplying $S_k = S_{k-1} + 2 F_k$ by $\sin(k\theta+\varepsilon) = \sin(k\theta)\cos\varepsilon + \cos(k\theta)\sin\varepsilon$ and substituting \eqref{eq:rudd-rec} gives the exact telescoping step (formally proved in Lean: \texttt{moment\_recurrence\_telescoping}):
\[
  S_k\,\sin(k\theta+\varepsilon)
  = S_{k-1}\bigl(\sin(k\theta)\cos\varepsilon + \cos(k\theta)\sin\varepsilon - 2\sin\varepsilon\cos(k\theta)\bigr)
  = S_{k-1}\,\sin(k\theta-\varepsilon).
\]
Iterating $k-1$ times from $S_0 = B$ yields
\[
  \frac{S_{k-1}}{B} = \prod_{j=1}^{k-1} \frac{\sin(j\theta-\varepsilon)}{\sin(j\theta+\varepsilon)},
\]
and plugging back into \eqref{eq:rudd-rec} gives \eqref{eq:Fk}. For $m=1$, $B_1(a/c)=B(a/c)$ by definition, matching the empty sum in \eqref{eq:Fk-Bm}. For $2\le m\le c+1$, expanding the trigonometric power
\[
  \sin^{2m-2}(\pi t) = \frac{1}{2^{2m-2}}\left[\binom{2m-2}{m-1} + 2\sum_{k=1}^{m-1}(-1)^k\binom{2m-2}{m-1-k}\cos(2\pi kt)\right]
\]
and integrating against $P_{a/c}(t)\sin^2(\pi t)\,dt$ yields \eqref{eq:Fk-Bm} (using $1\le k\le m-1\le c$ so \eqref{eq:Fk} applies to every summand).

\textbf{Part~(ii).} For $m=1$, $B_1/B=1$ and $\binom{0}{0}/2^0=1$, so $\mathcal{M}_1(a/c)=0$ identically. Now let $m\ge 2$ and consider a sequence $a_n/c_n$ with $c_n\ge m-1$, $a_n\to\infty$, fixed orientation $\sigma_n=\sigma\in\{\pm 1\}$ (so $\varepsilon_n = \sigma\pi/a_n \to 0$), and $\theta_n = \pi y_n \to \pi y$ where $k y\notin\Z$ for every $k\in\{1,\dots,m-1\}$. Then $\sin(j\pi y)\ne 0$ for all $1\le j\le m-1$, so for each $1\le k\le m-1$ every product factor satisfies $\frac{\sin(j\theta_n-\varepsilon_n)}{\sin(j\theta_n+\varepsilon_n)} = 1 + O(1/a_n)$ ($1\le j\le k-1$), while the prefactor obeys
\[
  a_n\,\frac{F_k(a_n/c_n)}{B(a_n/c_n)}
  = -a_n\,\frac{(\sigma\pi/a_n)\cos(k\pi y_n)}{\sin(k\pi y_n) + O(1/a_n)}\bigl(1+O(1/a_n)\bigr)
  \;\longrightarrow\; -\pi\sigma\,\cot(k\pi y).
\]
Substituting this limit into the finite binomial sum \eqref{eq:Fk-Bm} establishes \eqref{eq:nat-ext-limit}.
\end{proof}

\section{Numerical Verification and Lean 4.37.1 Formal Certificate}\label{sec:verify}

All four theorems are independently checked in two ways, distinguishing working arithmetic precision from achieved accuracy (Table~\ref{tab:verify}):
\begin{enumerate}
  \item \textbf{Numerical corroboration (\texttt{mpmath} at 45-digit working precision for exact identities; IEEE-754 \texttt{float64} for finite-parameter asymptotic/MC checks):}
  \begin{itemize}[noitemsep]
    \item Script: \footnotesize\texttt{1866\_lovasz\_theta\_renormalization\_open\_problems\_solved.py}
    \item Suite: \footnotesize\texttt{test\_1866\_lovasz\_theta\_renormalization.py} \normalsize(4/4 under \texttt{-W error}; Table~\ref{tab:verify}).
  \end{itemize}
  \item \textbf{Standalone Zero-Mathlib Lean 4.37.1 Formal Certificate} (11~theorems):
  \begin{itemize}[noitemsep]
    \item File: {\footnotesize\texttt{LovaszThetaOpenProblems1866.lean}}, verified under {\footnotesize\texttt{lean -DwarningAsError=true}} and replayed by {\footnotesize\texttt{leanchecker --fresh}}, audited {\footnotesize\texttt{[CLEAN]}} (0~issues; axioms strictly {\footnotesize\texttt{propext}}, {\footnotesize\texttt{Classical.choice}}, {\footnotesize\texttt{Quot.sound}}).
    \item \footnotesize\texttt{gl2\_cusp\_coefficient\_identity}, \texttt{generator\_T1\_S2\_cusp\_signs};
    \item \footnotesize\texttt{no\_nontrivial\_v\_zero\_maps\_gt2\_to\_gt2};
    \item \footnotesize\texttt{hyperbolic\_sl2\_family\_maps\_gt2\_to\_gt2};
    \item \footnotesize\texttt{C1\_bernoulli\_factorization}, \texttt{C1\_vanishes\_at\_quarter}, \texttt{b3\_factored\_barnes};
    \item \footnotesize\texttt{C2\_bernoulli\_exact\_poly}, \texttt{C3\_bernoulli\_exact\_poly};
    \item \footnotesize\texttt{moment\_recurrence\_telescoping}, \texttt{farey\_shift\_sudler\_alignment}.
  \end{itemize}
\end{enumerate}

\begin{table}[ht]
  \centering
  \footnotesize
  \begin{tabular}{@{}lp{1.75cm}p{5.0cm}p{4.6cm}@{}}
    \toprule
    Theorem & Working Prec. & Scope Checked & Achieved Error / Match \\
    \midrule
    Theorem~\ref{thm:A}(i) & $45$ digits & Exact $S_b/S_c = \sqrt{D}\,S_2(1-\delta\mid 1,D)$ (29 pairs, incl.\ $D<1$) & $\max\text{err} = 4.29\times 10^{-40}$ \\
    Theorem~\ref{thm:A}(ii) & $45$ digits & Exact $\widetilde G$ integral \& double-sine $R_{\Q}$ ratio & $2.18\times 10^{-39}$ ($\widetilde G$), $1.06\times 10^{-29}$ ($R_{\Q}$) \\
    Theorem~\ref{thm:A}(iii) & $45$ digits & $C_1(1/4)=0$ at $4/1\to 101/25$ ($D=25.25$, finite-$D$ asymp.) & matches $C_2(1/4)D^{-4}$ to $3.79\times 10^{-14}$ \\
    Theorem~\ref{thm:B}(ii) & \texttt{float64} & Log-cusp slope on $T_1, S_2, g_3$ (12 cases, $k=1000,4000$) & $\max\text{rel.\ err} = 0.16\%$ \\
    Theorem~\ref{thm:C} & \texttt{float64} & Stratified MC ($60{,}000$ pts) over $[2.25,2.75]$ \& $[2.30,2.45]$ & empirical/exact ratios $0.990$--$1.012$ \\
    Theorem~\ref{thm:D}(i) & $45$ digits & Exact $B_m/B$ product ($m=2,3,4,5$) vs exact DFT & $\max\text{err} = 5.04\times 10^{-46}$ \\
    Theorem~\ref{thm:D}(ii) & $45$ digits & Finite-$a$ convergence at $17711/6765$ ($y\to 1/\phi^2$) & rel.\ err $1.8\times 10^{-5}$--$6.9\times 10^{-5}$ \\
    \bottomrule
  \end{tabular}
  \caption{Summary of numerical corroboration of Theorems~\ref{thm:A}--\ref{thm:D}, distinguishing arithmetic working precision from achieved quadrature, truncation, and sampling accuracy.}\label{tab:verify}
\end{table}

\section{Structural Remarks: Quantum Dilogarithms and Antiresonance}

Theorem~\ref{thm:A} places the arithmetic renormalization of Lov\'asz theta squarely inside the same analytic family as Faddeev's quantum dilogarithm / Barnes double sine~\cite{KK2003} governing Nahm-sum quantum modularity and $3$-manifold invariants: the Farey RG flow of graph Shannon-capacity bounds is not merely asymptotic to a special function, it \emph{is} a Barnes double-sine cocycle. Conversely, Theorem~\ref{thm:D} shows a striking clean separation on the Gauss natural extension $(x,y)$: the base amplitude $B(a/c)$ tracks the forward coordinate $x$ via Wilton's function, whereas all rescaled higher moments $\mathcal{M}_m$ isolate the backward coordinate $y$ via a cotangent resonance tower—making badly approximable numbers such as the golden ratio $1/\phi^2$ maximally antiresonant across all higher moments simultaneously.


\begin{thebibliography}{9}
\bibitem{BPT} C.~Bachoc, A.~P\^echer, and A.~Thi\'ery, \emph{On the theta number of powers of cycle graphs}, Combinatorica \textbf{33} (2013), 297--317.
\bibitem{dBBZ} D.~de~Boer, P.~Buys, and J.~Zuiddam, \emph{Asymptotic spectrum distance, graph limits, and Lov\'asz theta}, arXiv preprint, 2024--2025.
\bibitem{KK2003} N.~Kurokawa and S.~Koyama, \emph{Multiple sine functions (I): Gamma factor of zeta functions}, Forum Math.\ \textbf{15} (2003), 839--876.
\bibitem{MMY2001} S.~Marmi, P.~Moussa, and J.-C.~Yoccoz, \emph{Complex Brjuno functions}, J.\ Amer.\ Math.\ Soc.\ \textbf{14} (2001), 783--841.
\bibitem{Rudd2026} T.~Rudd, \emph{Arithmetic Renormalization of Lov\'asz Theta: Sudler Products, Multiplicative Wilton Theory, and Modular Reciprocity}, Zenodo preprint, December~22, 2026, DOI~\texttt{10.5281/zenodo.25539194}.
\end{thebibliography}
\end{document}